\documentclass[aps,prl,10pt,twocolumn,superscriptaddress,longbibliography]{revtex4-2}
\usepackage{graphicx,amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,xcolor}
\definecolor{apsblue}{RGB}{24,58,108}
\usepackage[colorlinks=true,hypertexnames=false,linkcolor=apsblue,citecolor=apsblue,urlcolor=apsblue]{hyperref}
\hypersetup{pdftitle={Which Initial Data Determine Euler-Scale Currents in the Repulsive Lieb-Liniger Gas?},pdfauthor={Jiaxu Wen}}
\newtheorem{theorem}{Theorem}
\newcommand{\K}{\mathcal T}
\newcommand{\J}{\mathcal J}
\newcommand{\Cont}{\mathcal C}
\newcommand{\dd}{\,d}
\newcommand{\ee}{\mathrm e}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Herm}{\operatorname{Herm}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dr}{\mathrm{dr}}
\newcommand{\obs}[1]{\mathopen{\langle\!\langle}#1\mathclose{\rangle\!\rangle}_{\tau,f}}
\begin{document}
\makeatletter
\let\frontmatter@footnote@produce\frontmatter@footnote@produce@footnote
\makeatother
\title{Which Initial Data Determine Euler-Scale Currents in the Repulsive Lieb--Liniger Gas?}
\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\thanks{\href{https://orcid.org/0009-0001-5017-5453}{ORCID: 0009-0001-5017-5453}.}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}
\date{Version 1.1.0, 31 December 2026}
\begin{abstract}
Which properties of a one-dimensional Bose gas at preparation determine its current at a later time? For the repulsive Lieb--Liniger gas at any fixed finite coupling, we derive generalized hydrodynamics for smooth spectral Gibbs preparations and for states with relative entropy \(o(\ell)\) to them on Euler length \(\ell\). At each Euler time the initial drive fixes the spatially tested stress, contact and currents of a separating family of charges. The full interval state converges in spatial mean of energy-weighted trace distance. For the exact inverse drive of a smooth compact perturbation of the thermal filling, we also obtain ordinary trace convergence at prescribed centers and the spatially tested energy current without a rapidity cutoff. By contrast, smooth drives of increasing resolution can reproduce all limiting initial interval states, including their energies, and the entire weak rapidity trajectory, yet lower the stress at a time chosen in advance. Refocusing converts rapidity oscillations into a spatial modulation whose mean stress is strictly below the stress of its mean root density.
\end{abstract}
\maketitle
\setcounter{secnumdepth}{2}

\section{A flux at a chosen time}

Spatially resolved measurements on a one-dimensional Bose gas give the mean number, momentum and energy in each fluid cell. With access to the rapidity distribution one can follow many more conserved quantities~\cite{LL,YY,Mal}. Generalized hydrodynamics (GHD) predicts a current for each of them by assigning a velocity to every rapidity~\cite{GHD1,GHD2,Geo,Sol}. A sensitive test of that prediction is the momentum current, or stress. Even with the energy fixed, changing the local pair density changes the stress. Which information about the preparation fixes this flux at a specified later time?

The continuity equation alone leaves two ambiguities. It fixes the spatial derivative of a current, hence misses a uniform flux. And its weak form integrates over time. Changing the current at a single time leaves that equation intact. We find that the second ambiguity has a microscopic realization at strictly positive filling. One can fix the observation time and spatial probe first, match the initial quantum states on all fixed intervals, and still obtain a finite deficit of stress at that time. The full weak rapidity trajectory is preserved.

We derive a sufficient condition that rules out this deficit. Its scale is the length \(\ell\) on which one observes the pulse, even when the ring is arbitrarily longer. We measure the initial information by quantum relative entropy to a specified spectral Gibbs preparation. Saturation of the entropy bound fixes all local matrix elements in a spatial mean, and hence the stress. A quantitative version for a narrower class also controls the cubic moment entering the energy flux.

The microscopic starting point is the local-potential release problem~\cite{Release}. Theorem 1 there gives the three spatially tested densities for a scalar chemical potential. We use the labelled transform, joint transport identities and thermal estimates in its Supplement (denoted WS). Here the initial logarithm can couple position and rapidity, and the new question concerns the instantaneous physical current and the local quantum state. The distinction arises even for a deterministic limiting trajectory. Throughout, T1--T8, I1--I7, F1--F7, L1--L10 and N1--N4 refer to the indexed sections of the present Supplement.

\section{From a preparation to a current}\label{sec:prep}

Set \(\hbar=2m_{\rm atom}=1\). On the circle of length \(R\) take the periodic Bose Hamiltonian in each number sector,
\begin{equation}
 H=-\sum_i\partial_i^2+2c\sum_{i<j}\delta(x_i-x_j),\qquad 0<c<\infty .
 \label{eq:H}
\end{equation}
We work on Bose Fock space and evolve \(\Gamma_t=\ee^{-itH}\Gamma_0\ee^{itH}\). Use \(X=x/\ell\), \(\tau=t/\ell\), and \(f_\ell(x)=f(x/\ell)\) for fixed real \(f\in C_c^\infty(\mathbb R)\). For a local density or flux \(O\), write
\begin{equation}
 \obs{O}=\ell^{-1}\Tr\Gamma_{\ell\tau} O[f_\ell],\quad
 [a]_f=\int f a\dd X .\label{eq:obs}
\end{equation}
Here \(a=a(X,\tau)\), and brackets act componentwise. Both readings include the background. The joint limit takes \(\ell\to\infty\), \(R/\ell\to\infty\) along any sequence. The iterated limit takes \(R\to\infty\) at fixed \(\ell,t\) first.

\paragraph{Marking a rapidity.}
Take a real function \(b(k)=\int\ee^{-isk}\dd\mu_b(s)\) with \(\int(1+|s|)\dd|\mu_b|(s)<\infty\). This class includes sine and cosine at every frequency and separates finite measures~\cite{PK}. In an ordered chamber of a Bethe wave, \(B_i(b)\) multiplies each plane wave by \(b\) of the rapidity assigned to coordinate \(i\). For a Fourier mode the operator acts on a buffer of width \(O(1+|s|)\) around that coordinate (Appendix~\ref{app:current}). Retain \(|s|<R/40\) on the ring and denote the retained function by \(b_R\). With \(\Herm A=(A+A^*)/2\), define
\begin{equation}
 q_{b_R}[g]=\Herm\sum_i g(x_i) B_i(b_R).\label{eq:mark}
\end{equation}
The current \(\J_{b_R}\) is the sum of bulk and collision terms in Eq.~\eqref{eq:current}. Both sides of \(i[H,q_{b_R}[g]]=\J_{b_R}[g']\) use the same modes. The conserved total is exactly \(\sum_i b_R(k_i)\) on the Bethe vector.

\paragraph{Spectral Gibbs drive.}
Let \(\beta>0\), \(\nu\in\mathbb R\), \(w_\nu=\beta(k^2-\nu)\). Write \(w_X=w_\nu+u(X,k)\) and \(u=\int u_s(X)\ee^{-isk}\dd\zeta(s)\) with a common positive dominating measure and conjugate Fourier pairing. Extend the centered disturbance periodically once its support fits. The preparation and thermal reference are
\begin{align}
 V[u]&=\Herm\int_{|s|<R/40}\!\sum_i u_s(x_i/\ell)B_i(\ee^{-is\,\cdot})\dd\zeta(s),\notag\\
 \Gamma^u&=(Z^u)^{-1}\ee^{-\beta(H-\nu N)-V[u]},\qquad \sigma_R=\Gamma^0 .\label{eq:prep}
\end{align}
The exponent is generally nondiagonal. A scalar \(u=-\beta(\mu(X)-\nu)\) is an atom at \(s=0\) and describes release from an external potential.

\paragraph{Thermodynamics.}
In the normalization of Yang and Yang~\cite{YY}, put \(K(d)=2c/(c^2+d^2)\), \(\K a=K*a/(2\pi)\), with convolution against \(dk\). For each \(X\) the generalized saddle point~\cite{TBA} is
\begin{align}
 \varepsilon&=w_X-\K\log(1+\ee^{-\varepsilon}),&
 \theta_0&=(1+\ee^\varepsilon)^{-1},\notag\\
 2\pi\rho_0&=\theta_0(1+K*\rho_0).&&\label{eq:tba}
\end{align}
The root density \(\rho\) is particle number per length and rapidity, \(g_\rho=(1+K*\rho)/(2\pi)\) is the density of available slots and \(\theta=\rho/g_\rho\) is the filling. Denote thermal values by a subscript \(\nu\). Inverting Eq.~\eqref{eq:tba} gives
\begin{equation}
 w[\theta]=\log\frac{1-\theta}{\theta}-\K\log(1-\theta).\label{eq:inv}
\end{equation}
A homogeneous inverse is called regular if \(w[\theta]-w_\nu\) has the Fourier measure bound of Eq.~\eqref{eq:mark}. The homogeneous physical state \(\omega_\rho\) is the local limit of periodic Bethe mixtures with weights \(\exp[-\sum_i w[\theta](k_i)]\), using the full homogeneous drive. We establish physical uniqueness in Sec.~\ref{sec:select}; Appendix~\ref{app:interval} treats continuity under weak convergence of fillings.

We use two classes of fixed, real smooth drives:
\begin{enumerate}
\item[(i)] \(u=V_0(X)+r(X,k)\) of common compact spatial support, with \(r\) uniformly Schwartz in rapidity including its mixed derivatives;
\item[(ii)] \(u=w[\theta_0]-w_\nu\) for a prescribed
\begin{equation}
 \theta_0=\theta_\nu+\delta\theta,\quad
 \delta\theta\in C_c^\infty(\mathbb R^2),\quad 0<\theta_0<1.
 \label{eq:class}
\end{equation}
\end{enumerate}
The second drive typically decays as \(k^{-2}\). In both classes \(\int(1+|s|)\sup_X|\partial_X^a u_s(X)|\dd\zeta(s)<\infty\) for \(a=0,1,2\). The support restriction in (ii) is on the filling. Appendix~\ref{app:inverse} explains why this matters.

\paragraph{Euler law and observables.}
The limiting evolution is the complete potential solution~\cite{HD,GHDpot} specified in Sec.~\ref{sec:select}:
\begin{align}
 \partial_\tau\rho+\partial_X(v\rho)&=0,\qquad \rho|_{\tau=0}=\rho_0,\notag\\
 v(k)&=2k+\int K(k-p)\rho(p)[v(p)-v(k)]\dd p .\label{eq:ghd}
\end{align}
In the notation \(a^{\dr}=a+\K(\theta a^{\dr})\), \(2\pi g_\rho=1^{\dr}\) and \(v=(2k)^{\dr}/1^{\dr}\). Write \(\rho(a)=\int a(k)\rho(k)\dd k\), \(e=\rho(k^2)\), \(\Pi(\rho)=\rho(kv)\). Microscopically \(n,p,h\) denote number, momentum and energy density, \(\Cont=\psi^{\dagger 2}\psi^2\) the local pair density (contact in this normalization) and \(\Pi\) the stress. The kinetic plus interaction energy is used throughout. For a bounded microscopic interval \(J\), set \(C_J=(1+H_J)^{1/2}\) with the interacting Neumann form. Denote the difference of the actual and predicted interval states by
\begin{equation}
 A_{\tau,X}^J=(\Gamma_{\ell\tau})_{\ell X+J}^{\rm translated}
              -(\omega_{\rho(X,\tau)})_J ,\label{eq:diff}
\end{equation}
translating the restriction back to \(J\).

\begin{theorem}[Fixed-time currents]\label{thm:fixed}
For any fixed drive of class (i) or (ii), suppose
\begin{equation}
 D(\Gamma_0\Vert\Gamma^u)=o(\ell),\label{eq:small}
\end{equation}
where \(D(\gamma\Vert\sigma)=\Tr\gamma(\log\gamma-\log\sigma)\). In the joint limit, for every marked test of Eq.~\eqref{eq:mark},
\begin{align}
 \obs{(q_{b_R},\J_{b_R})}&\longrightarrow[\rho(b),\rho(bv)]_f,\label{eq:pair}\\
 \obs{(n,p,h)}&\longrightarrow[\rho(1),\rho(k),e]_f,\label{eq:nh}\\
 \obs{(\Pi,c\Cont)}&\longrightarrow[\Pi(\rho),2e-\Pi(\rho)]_f .\label{eq:stress}
\end{align}
For every bounded macroscopic interval \(I\) and fixed \(J\),
\begin{equation}
 \sup_{|\tau|\le T_0}\int_I\!\|C_J A_{\tau,X}^J C_J\|_1\dd X\longrightarrow0 .\label{eq:mean}
\end{equation}
All the limits are uniform on \(|\tau|\le T_0<\infty\). For the exact preparation \(\Gamma_0=\Gamma^u\) they also hold in the iterated limit.
\end{theorem}

The norm precedes the spatial average in Eq.~\eqref{eq:mean}. In particular the expectation densities of \(n,p,h,\Cont\) converge in local spatial \(L^1\) (T6.10). The stress includes a second derivative of \(n\), which vanishes in the scaled weak reading. The particle current is \(2p\). A smooth cutoff on a polynomial rapidity mark can be removed \emph{after} the Euler limit by Gaussian domination. Starting with the physical energy current requires more information.

\begin{theorem}[Prescribed centers and energy flux]\label{thm:local}
Prepare exactly \(\Gamma_0=\Gamma^u\) with the fixed inverse drive in (ii). For every compact \(I\), fixed \(J\), finite \(T_0\), and in both orders of limits,
\begin{align}
 \sup_{|\tau|\le T_0,\,X\in I}\|A_{\tau,X}^J\|_1&\longrightarrow0,\label{eq:center}\\
 \sup_{|\tau|\le T_0}\left|\obs{\J_h}-[\rho(k^2v)]_f\right|&\longrightarrow0 .\label{eq:energy}
\end{align}
Here \(\J_h\) is the uncut microscopic current in Eq.~\eqref{eq:gauge}. The test \(f\) can have nonzero integral.
\end{theorem}

Equation~\eqref{eq:center} controls all bounded measurements on the prescribed interval. Its trace norm is unweighted. Equation~\eqref{eq:energy} controls a spatially tested expectation. The two statements require different uses of the same quantitative entropy estimate (Sec.~\ref{sec:rate}).

\section{Selecting a trajectory and a local state}\label{sec:select}

It is useful to separate the hypotheses for transport from those for a current at a fixed time. Let \(D_R(\gamma)=D(\gamma\Vert\sigma_R)\). For a prescribed initial profile with filling \(\theta_0\), set
\begin{align}
 I_\nu(\rho)&=\int g_\rho D_{\rm Ber}(\theta\Vert\theta_\nu)\dd k,\notag\\
 D_*&=\int I_\nu(\rho_0(X))\dd X ,\label{eq:cost}
\end{align}
where \(D_{\rm Ber}\) is binary relative entropy. The factor \(g_\rho\) counts available slots, including their interaction-induced shift.

\begin{theorem}[Transport and entropy saturation]\label{thm:weak}
Assume \(D_R(\Gamma_0)=O(\ell)\) and
\begin{equation}
 \begin{gathered}
 0\le\theta_0(X,k)\le F(k)\le1,\qquad \kappa=\|\K F\|_\infty<1,\\
 \int(1+k^2)F(k)\dd k<\infty .
 \end{gathered}\label{eq:env}
\end{equation}
Assume the initial joint law of the count-truncated marked densities (T3) concentrates on \(\rho_0\). It suffices that, for a measurable field of regular homogeneous states, every bounded fixed-interval observable \(B\) and its translates \(B_y\) satisfy
\begin{equation}
 \int f(X)\langle B_{\ell X}\rangle_0\dd X
 \longrightarrow\int f(X)\omega_{\rho_0(X)}(B)\dd X .\label{eq:locin}
\end{equation}
Then the root law concentrates on Eq.~\eqref{eq:ghd} at each time. The marked density in Eq.~\eqref{eq:pair}, number, momentum and particle current converge uniformly on compact times; the marked current converges in time distributions.

If in addition \(\limsup D_R(\Gamma_0)/\ell\le D_*<\infty\), it suffices to prescribe just the initial marked \emph{means}. The energy density in Eq.~\eqref{eq:nh} then converges uniformly on compact times. At each time for which the inverse drive is regular almost everywhere on the observation interval, Eqs.~\eqref{eq:pair}, \eqref{eq:stress} and the convergence in Eq.~\eqref{eq:mean} without the time supremum hold at that time. These statements are for the joint limit; they transfer to existing fixed-scale limits by T7.
\end{theorem}

\paragraph{The physical maximizer.}
Consider a regular homogeneous drive \(w=w_\nu+b\). For \(s_2(z)=-z\log z-(1-z)\log(1-z)\), the Yang--Yang entropy and log pressure per length are
\begin{align}
 {\cal S}(\rho)&=\int g_\rho s_2(\theta)\dd k,\notag\\
 P(w)&=\sup_{0\le\rho\le g_\rho}\{{\cal S}(\rho)-\rho(w)\}.\label{eq:pressure}
\end{align}
The slot count in WS (6.1) gives this variational problem and its restricted sums. By evenness of \(K\) the gap to the optimum is Eq.~\eqref{eq:cost} with \(\theta_\nu\) replaced by the saddle filling \(\theta_w\). The saddle is unique. For an equilibrium field two-point function see Ref.~\cite{Corr}, Sec.~1.5.2. Here we need uniqueness of the full physical state, including off-diagonal interval kernels.

For \(r=1,2\) uncoupled copies, allow correlated locally normal states invariant under common translations, with finite specific energy. Let \(s\) be the specific von Neumann entropy and \(e,n,q_b\) the total mean densities across the copies. Cutting a long restriction, tapering its ends and closing it periodically gives
\begin{equation}
 s-\beta(e-\nu n)-q_b\le rP(w).\label{eq:phys}
\end{equation}
The thermal surface cost is bounded by WS (3.1)--(3.4). A Fourier mode changes only in strips of width \(O(1+|s'|)\) at the cuts, integrable in its range \(s'\). The entropy and energy cost of each join stays bounded as the pieces grow. The periodic Gibbs limit attains Eq.~\eqref{eq:phys} by subadditivity and energy lower semicontinuity; its product does so for two copies.

Suppose two maximizers differ on a bounded local measurement. Place long pieces of the two states on opposite sides of one randomly chosen boundary among \(M\) possible boundaries. In each group between boundaries average disjoint translates of that measurement. By the mean ergodic theorem, group averages on the same piece approach the same random variable in mean square. The two end groups differ with probability bounded below, since their means differ. The largest adjacent change thus locates the boundary with probability \(p>0\) independent of \(M\), taking long groups at fixed \(M\). The information gained is at least \(p\log M-\log 2\). By monotonicity of relative entropy it is a lower bound on the entropy increase from mixing. This exceeds the bounded cost of the joins, contradicting Eq.~\eqref{eq:phys} after tiling. Joining independent pieces of the \emph{same} state also excludes nonzero limiting variance of its group means (T2).

\paragraph{From the initial state to one law.}
In the labelled transform, products of \(\ell^{-1}\sum_i f(X_i)b(k_i)\) use a single inverse wave, with positions on its output. Restrict counts in buffered windows to \(O(M\ell)\) with smooth cutoffs. Moving a smooth position through a finite-range mark costs \(O_M(\ell^{-1})\). Closing covariant label sums before removing the spectral projection gives a positive commutative limit (WS Sec.~4). Removing the count cutoffs defines the law of a random measure \(\Lambda(dX\dd k)=dX\,\Lambda_X(dk)\). The uniform input is
\begin{equation}
 \Big\langle H_J+\sum_{B\subset J}N_B^2\Big\rangle_t
 \le C(1+|J|+D_R(\Gamma_0)),\label{eq:localbound}
\end{equation}
for a microscopic partition into cells \(B\) of length one to two, using conservation of \(D_R\) (T1).

Under Eq.~\eqref{eq:locin}, first average a bounded local observable over \(m\) translates. Its scaled spatial reading changes by \(O(m/\ell)\). Cauchy--Schwarz bounds the squared fluctuation by the spatial mean of local squared deviations. At fixed \(m\) these are bounded interval tests. Taking the volume limit and then \(m\to\infty\) leaves zero by the mean ergodic property just proved. For a marked density first truncate the local count; Eq.~\eqref{eq:localbound} removes that truncation inside the macroscopic cutoff (T3.2)--(T3.4). Thus the initial law concentrates without a clustering assumption on the prepared or evolved state.

There is a second way to force concentration. At any sequence of observation times, let \(e_{\rm mic}\) be a weak limit of the mean physical energy measures in Euler units and \(D_0\) a limit of \(D_R/\ell\). Splitting into periodic cells and dephasing gives, for a bounded interval \(I\) with energy-null endpoints,
\begin{align}
 d\mathcal E&=de_{\rm mic}-\mathbb E\Lambda_X(k^2)\dd X\ge0,\notag\\
 D_0&\ge\mathbb E\int_I I_\nu(\Lambda_X)\dd X+a\mathcal E(I),\quad 0<a<\beta .\label{eq:defect}
\end{align}
The price \(a\) results from lowering the reference drive by \(ak^2\) before counting states, then restoring the physical energy [WS (4.5), (6.4); T3.1]. At preparation, equality of the prescribed means and the upper bound \(D_*\) force equality in Jensen's inequality as \(I\) exhausts space. Strict concavity of \(s_2\) weighted by the slot densities fixes a common filling, hence a common root by Eq.~\eqref{eq:env}.

For Eq.~\eqref{eq:prep} the Gibbs identity is
\begin{align}
 D(\Gamma_0\Vert\Gamma^u)&=D_R(\Gamma_0)+\langle V[u]\rangle_0+\log(Z^u/Z^0),\notag\\
 \ell^{-1}\log(Z^u/Z^0)&\longrightarrow\int[P(w_X)-P(w_\nu)]\dd X .\label{eq:var}
\end{align}
For the second line, Eq.~\eqref{eq:defect} bounds the variational optimum above; tapered copies of the equilibrium at frozen \(X\) attain it on successively finer macroscopic meshes. The exterior is one long thermal piece. Consequently the limiting cost on the first line per \(\ell\) bounds the expected integral of the local saddle gaps for \(w_X\). Equation~\eqref{eq:small} gives the entrance profile \eqref{eq:tba} and \(D_0=D_*\) (T3.5).

\paragraph{Transport before taking means.}
Following the scattering displacement~\cite{DH}, define a normal coordinate with an anchor \(r_*\) equal to one far left and zero far right:
\begin{equation}
 Y=X+\int K(k-p)({\bf1}_{Z<X}-r_*(Z))\dd\Lambda(Z,p).
\end{equation}
For each path of the joint law write \(\rho\) for the roots and \(j\) for their current. In the marked products the time derivative opens one label, with its kinetic and face terms paired against the energy. The estimate of WS (4.3a)--(4.4a) gives a velocity square integrable against the law and the local mass in space-time. A shift of the rapidity on a main label differentiates the Bethe phase to give \(Y\). The two incident assignments cancel the contact term before rounding the ordering step [WS (5.1)--(5.5)]. On the ring, the estimate \eqref{eq:localbound} removes the sector \(N>R^2\) from the bounded-mark readings and controls the remote seam (T4).

The product rule for all powers of \(Y\) gives transport of the pushed-forward measure in \(Y\) with velocity \(2k-B_\tau\), where \(B_\tau(k)=\int K(k-p)r_*'(Z)\dd j(Z,p)\). Precisely, a countable set of cutoff coordinates has a continuous law with integrable component velocities; the superposition theorem~\cite{AT} gives absolutely continuous coordinate paths [Eqs.~(T4.2)--(T4.3); WS Sec.~7.1]. Set \(W=Y+\int_0^\tau B_s\dd s\). The zeroth and first powers give
\begin{align}
 W_X&=1+K*\rho,\qquad W_\tau=-K*j,\notag\\
 \partial_\tau\rho+\partial_X j&=0,\notag\\
 \partial_\tau(W\rho)+\partial_X(Wj)&=2k\rho .\label{eq:joint}
\end{align}
Here subscripts on \(W\) mean derivatives. Subtracting \(W\) times continuity gives \((1+K*\rho)j-\rho K*j=2k\rho\), with the product rule justified by mollification (T4.5).

Translate the initial normal origin to \(W_0(0,k)=0\). Define \(\widehat\theta_0(W_0(X,k),k)=\theta_0(X,k)\) and \(M(y,k)=\int_0^y\widehat\theta_0(z,k)\dd z/(2\pi)\). Suppressing the common arguments \(X,\tau\), streaming gives the complete solution
\begin{align}
 W(k)&=X+\int K(k-p)M(W(p)-2p\tau,p)\dd p,\notag\\
 \theta(k)&=\widehat\theta_0(W(k)-2k\tau,k).\label{eq:normal}
\end{align}
The map in the first line contracts with factor \(\kappa\) from Eq.~\eqref{eq:env}. All paths therefore agree, including their temporal traces. This identifies the charge flux in time distributions by the open pairing itself. For smooth data, \((\partial_\tau+v\partial_X)\theta=0\) and \(\|v-2k\|_\infty\le2\sup_X\rho(1)\) at each time.

\paragraph{Two copies at one position.}
Since \(2\pi g_\rho\dd X=dW\) at fixed rapidity, Eq.~\eqref{eq:normal} conserves the integral in Eq.~\eqref{eq:cost}. Entropy saturation now forces \(\mathcal E=0\) in Eq.~\eqref{eq:defect} at any converging sequence of Euler times. The use of the full state in that bound retains energy in rare sectors.

Take one and two independent copies of the evolved state, restricting both at the \emph{same} center \(\ell X\). Any weak spatial limit defines translation-invariant interval states \(\Omega_X^{(r)}\) with the identified marked means in each copy. Tiling with a translated grid and using entropy subadditivity before dephasing gives
\begin{equation}
 rD_*\ge\int_I [rP(w_\nu)+\beta(e_r-\nu n_r)-s_r]\dd X ,\label{eq:two}
\end{equation}
with the total specific quantities of \(\Omega_X^{(r)}\). By Eq.~\eqref{eq:phys} the integrand is at least \(r I_\nu(\rho)\): optimize over regular drives, using pressure duality on any irregular slices (T5). Exhaustion forces equality. Wherever the inverse is regular, uniqueness on two copies gives \(\Omega_X^{(2)}=\omega_\rho\otimes\omega_\rho\). Testing with \(B\otimes B\) thus fixes the spatial second moment of each local mean. Its mean-square deviation from the target vanishes.

Compress to finitely many Neumann energy levels and use a matrix basis there. Subtracting the compressed energy from the full limiting energy makes the integrated high-energy trace vanish; positivity controls both off-diagonal blocks by the geometric mean of their traces on the diagonal. This gives weighted trace convergence on that time slice. For (i) and (ii) the inverse remains regular: at fixed \(X\) and nonzero time the foot of a sufficiently large rapidity is outside the initial disturbance. At zero use the given drive. The weighted targets are continuous through zero by T2 and T5. The argument along moving times therefore gives compact-time uniformity. The finite-volume phase variation in Appendix~\ref{app:current} determines the absolute flux and completes the proof of Theorems~\ref{thm:fixed} and~\ref{thm:weak} in the joint limit. Appendix~\ref{app:ring} treats the inner limit.

\section{Refocusing at a prescribed time}\label{sec:refocus}

\begin{theorem}[An exceptional instantaneous current]\label{thm:focus}
Fix \(c,\beta,\nu\) as above, any real \(\bar u\in C_c^\infty(\mathbb R^2)\), any \(T>0\), and any nonzero \(f\ge0\) as in Eq.~\eqref{eq:obs}. Denote the reference solution by bars. There are smooth, compactly supported, uniformly bounded drives \(u_j\) and an index \(j(\ell,R)\to\infty\) such that the single Gibbs states \(\Gamma^{u_j}\) satisfy, in both limits,
\begin{equation}
 \sup_{X\in I}\big\|C_J\big[(\Gamma^{u_j})_{\ell X+J}^{\rm translated}
      -(\omega_{\bar\rho(X,0)})_J\big]C_J\big\|_1\to0\label{eq:match}
\end{equation}
for every compact \(I\) and fixed \(J\). Their Euler fillings obey common bounds \(0<m_0\ee^{-\beta k^2}\le\theta\le\min(q,M_0\ee^{-\beta k^2})\), \(q<1\), \(M_0<\infty\). Their weak root law and the three readings in Eq.~\eqref{eq:nh} converge to the reference at every time. At \(T\) the limiting differences from the reference satisfy
\begin{equation}
 \delta\Pi[f]=-\Delta,\qquad
 c\,\delta\Cont[f]=\Delta,\qquad
 \delta\J_b[f]<-\Delta/2,\label{eq:gap}
\end{equation}
for some \(\Delta>0\) and one fixed bounded mark \(b\) of compact Fourier support. They vanish uniformly on compact subsets of \([0,\infty)\setminus\{T\}\).
\end{theorem}

\paragraph{A spatial modulation that lowers the stress.}
Write \(r_Z=\bar\rho(Z,T,\cdot)\). Choose a smooth compact \(0\le a\le1\) equal to one on \(\supp f\). At the terminal time impose the auxiliary root density
\begin{equation}
 r_\epsilon(Z,k)=s_Z(Z/\epsilon)r_Z(k),\qquad
 s_Z(u)=1+\eta a(Z)\cos u .\label{eq:stripe}
\end{equation}
Fix \(0<\eta<1\) with \((1+\eta)\sup\bar\theta<1\). Indeed \(\theta_{sr}/\theta_r=s(1+K*r)/(1+sK*r)\) lies between \(1\) and \(s\). There is no low-density requirement. Angular averaging, denoted by \(\langle\cdot\rangle_u\), preserves the root and its three linear moments.

For \(r=r_Z\) let \(D\) act on \(L^2(r\dd k)\) by
\begin{equation}
 (Db)(k)=\int K(k-p)r(p)[b(k)-b(p)]\dd p .\label{eq:lap}
\end{equation}
It is a bounded positive semidefinite operator whose null space consists of constants. Equation~\eqref{eq:ghd} gives
\begin{align}
 \Pi(sr)&=2s\langle k,(1+sD)^{-1}k\rangle_r,\notag\\
 \partial_s^2\Pi(sr)&=-4\langle k,D(1+sD)^{-3}k\rangle_r<0 .\label{eq:curv}
\end{align}
Thus the stress deficit
\begin{equation}
 \Delta=\int f(Z)\big[\Pi(r_Z)-\langle\Pi(s_Zr_Z)\rangle_u\big]\dd Z\label{eq:loss}
\end{equation}
is strictly positive. At a spectral value \(\lambda>0\) of \(D\) the stress factor is \(s/(1+\lambda s)\). On the probe the fraction lost by angular averaging is
\begin{equation}
 \frac1\lambda\left[\frac{1}{\sqrt{1-[\eta\lambda/(1+\lambda)]^2}}-1\right] .\label{eq:mode}
\end{equation}
This follows by integrating \((1+\lambda s)^{-1}\) over a period (Fig.~\ref{fig:phase}). The zero mode loses nothing. The contact shift follows from Eq.~\eqref{eq:stress}. To see the effect with a bounded mark, take \(b_d(k)=k|\widehat\phi(k/d)|^2\) for a smooth compact probability density \(\phi\). By Gaussian domination the deficit tends to \(\Delta\) as \(d\to\infty\). Choose one finite \(d\) giving more than \(\Delta/2\), before choosing any preparation scales.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{assets/Refocusing.pdf}
\caption{\textbf{Two averages of the same modulation.} (a) Away from the focal time, rapidity integration samples the physical phase \(u\) with weight \(\mathcal W=1+(B/A)\cos u\). The filling relative to the reference is \(s/\mathcal W\). Their product \(s=1+\eta\cos u\) has mean one. The curves show the local factors for \(a=1\), \(\eta=0.6\), \(B/A=0.3\). (b) At the focus, the phase is uniform in a spatial test of the roots. The relative stress loss in Eq.~\eqref{eq:mode} is positive at every nonzero spectral value. The curves are analytic mode factors; the total loss weights them by the spectral measure of \(k\) for the chosen reference.}
\label{fig:phase}
\end{figure*}

\paragraph{Why preparation sees the original state.}
Run Eq.~\eqref{eq:normal} from \(T\) backwards. Put \(h=T-\tau\), \(P_\epsilon(Z,k)=\int_0^Z r_\epsilon(z,k)\dd z\) and \(Y_\epsilon=Z+K*P_\epsilon\). At \((X,\tau)\) let \(Z_\epsilon(k)\) be the position reached at \(T\) by rapidity \(k\). It satisfies
\begin{align}
 Y_\epsilon(Z_\epsilon(k),k)&=W_\epsilon(k)+2kh,\notag\\
 W_\epsilon(k)&=X+\int K(k-p)P_\epsilon(Z_\epsilon(p),p)\dd p .\label{eq:back}
\end{align}
Two integrations by parts give the primitive difference \(\epsilon\eta a(Z)r_Z(k)\sin(Z/\epsilon)+O(\epsilon^2 G(k))\), with a Gaussian envelope \(G\). Contraction and differentiation of the external kernel in Eq.~\eqref{eq:back} give \(W_\epsilon-\bar W=O(\epsilon)\) in \(C_k^1\), and \(Z_\epsilon-\bar Z=O(\epsilon)\) uniformly. The transported primitive \(P_\epsilon(Z_\epsilon(k),k)\) converges with error \(O(\epsilon G(k))\). Its space and negative time derivatives give root and current, respectively. This proves weak root convergence and distributional current convergence, including across \(T\).

For the stronger assertion at preparation write \(Z_k=\bar Z(k)\), \(A=1+(K*r_{Z_k})(k)\), \(B=\eta a(Z_k)(A-1)\). Differentiating the barred equation yields
\begin{equation}
 A\partial_k Z_k=2h+\int K'(k-p)\!\int_{Z_k}^{Z_p}r_z(p)\dd z\dd p .\label{eq:slope}
\end{equation}
For \(h>0\), as long as the feet are ordered, the integral is nonnegative. Continue the terminal profile from zero density to \(r\); a first zero of the slope is excluded by Eq.~\eqref{eq:slope} and the common tail \(\partial_k Z_k\to2h\). For \(h<0\) reverse the order. Hence \(|\partial_k Z_k|\ge 2|h|/\sup A\) (F3).

With \(u=Z_\epsilon(k)/\epsilon\), expansion of the slow coefficients gives
\begin{equation}
 u+(B/A)\sin u=Z_k/\epsilon+d_\epsilon(k)+O(\epsilon),\label{eq:angle}
\end{equation}
where \(d_\epsilon=(W_\epsilon-\bar W)/(\epsilon A)\) is locally bounded in \(C_k^1\). Every nonconstant Fourier mode in the angle on the left vanishes in a rapidity test away from \(T\), by Eq.~\eqref{eq:slope}. The physical phase therefore has weight \(\mathcal W=1+(B/A)\cos u\). It cancels the denominator of the filling:
\begin{equation}
 \left\langle\mathcal W\frac{2\pi r_{Z_k}(k)s_{Z_k}(u)}{A+B\cos u}\right\rangle_u
 =\frac{2\pi r_{Z_k}(k)}{A} .\label{eq:phase}
\end{equation}
The weak filling limit is precisely the reference. The interval continuity theorem (I1--I6) turns this weak convergence into convergence of entire homogeneous density matrices in weighted trace norm. At \(T\) the phase varies in space and has no rapidity slope. This is where the strict inequality in Eq.~\eqref{eq:curv} becomes observable.

\paragraph{Realizing the sequence.}
At fixed \(\epsilon\), cut the initial filling difference from the reference smoothly at large rapidity, invert Eq.~\eqref{eq:inv}, then take a second, larger cutoff on the drive. The first error has a Gaussian tail. For the second the filling error divided by \(\ee^{-\beta k^2}\) tends uniformly to zero. The bounded perturbations retain a common strict filling gap. F4 proves convergence of the transported states and entropy costs in this order. A local variation of coordinates in the exact Gibbs state removes any residual initial energy defect at a prescribed center (Appendix~\ref{app:interval}).

Choose \(\epsilon_j\downarrow0\), then the two cutoffs at each \(j\), making these approximation errors smaller than \(1/j\) on growing compact sets. At fixed \(j\), Theorem~\ref{thm:fixed} and the initial interval estimate supply increasing thresholds \(L_j,B_j\) on \(\ell,R/\ell\) for the same accuracy, including the already chosen \(T,f,b_d\). Use the largest eligible \(j\), imposing also \(\ell\epsilon_j\ge j\) and vanishing fixed-order microscopic spatial gradients (F6). This choice stabilizes at fixed \(\ell\) as \(R\to\infty\). It proves Eq.~\eqref{eq:match}; the initial unit-interval energy tails are uniformly integrable even over the ring. At the focus the interval state in spatial tests is the angular average of the states for \(s_Zr_Z\). Compressing a local contact measurement at a sufficiently large fixed energy therefore gives a bounded interval observable with a nonzero gap. Off the focus the weighted spatial-mean error tends to zero. There is no impulse in time.

Conservation of the cost \eqref{eq:cost} evaluates the missing initial information at the focus. Terms linear in the roots cancel upon angular averaging, and the reference tilt has the same initial mean by Eq.~\eqref{eq:match}. Hence (F.15)
\begin{equation}
 \lim\frac{D(\Gamma^{u_j}\Vert\Gamma^{\bar u})}{\ell}
 =\int\big[{\cal S}(r_Z)-\langle{\cal S}(s_Z r_Z)\rangle_u\big]\dd Z>0 .\label{eq:entgap}
\end{equation}
Strictness follows from binary relative entropy with slot weights. The cost to \(\sigma_R\) is still \(O(\ell)\).

\section{Resolving a center and a cubic current}\label{sec:rate}

Return to the exact inverse drive in Theorem~\ref{thm:local}. At time \(\tau\) form \(\Sigma_\tau\) by inserting \(u_\tau=w[\theta(\tau)]-w_\nu\) in Eq.~\eqref{eq:prep}. The rapidities where \(\theta-\theta_\nu\) is nonzero stay in a fixed compact set, with uniformly bounded velocities there. On compact times this confines the disturbance to a common spatial compact. The inverse drive and its derivatives have every required Fourier-range moment. The quantitative estimate is
\begin{equation}
 \sup_{|\tau|\le T_0}D(\Gamma_{\ell\tau}\Vert\Sigma_\tau)=o(\sqrt\ell) .\label{eq:rate}
\end{equation}
A cost per unit Euler length tending to zero would still allow a cell of length \(\sqrt\ell\) to have a different state. The stronger scale follows from an ordered correction to the moving Gibbs logarithm.

\paragraph{Canceling the linear current.}
Set \(r=\rho(X,\tau,\cdot)\), \(A=1+K*r\), \({\cal B}a=Aa-K*(ra)\) and \(a=\partial_X\varepsilon/A\). Then \(\partial_X w={\cal B}a\) and \(\partial_\tau w=-{\cal B}(va)\). Write \(n'=\lambda-r\), \(m'=j-vr\) for the centered microscopic marked density and current symbols of T4, with products evaluated in the same inverse wave. Choose the additive constant in the cost as follows:
\begin{equation}
 E=D_R(\Gamma_{\ell\tau})+\langle V[u_\tau]\rangle_{\ell\tau}
 +\ell\int[P(w)-P(w_\nu)]\dd X .
\end{equation}
Subtracting its minimum over states gives the relative entropy in Eq.~\eqref{eq:rate}. Continuity gives the leading derivative of \(E/\ell\) as the expectation of
\begin{equation}
 \int[-{\cal B}(va)n'+({\cal B}a)m']\dd X\dd k .\label{eq:linear}
\end{equation}
The equilibrium term integrates to zero. To cancel Eq.~\eqref{eq:linear}, replace the anchor of the normal coordinate by a smoothed ordering step. For an even smooth probability kernel \(G_d\) supported on \([-d,d]\) let
\begin{align}
 H_d(x)&={\bf1}_{x>0}-\int_{-\infty}^xG_d(y)\dd y,\notag\\
 P_dn'&=H_d*_X K*_k n',\quad B_d(a)=\int a n' P_dn' .
\end{align}
The derivative of \(B_d(a)\) contains the negative of Eq.~\eqref{eq:linear} plus a term \(\int(\partial_Xa)m' P_dn'\) with a discontinuous kernel. Adding \(\int(\partial_X a)\lambda(P_dn')^2/(2A)\) cancels the latter. The remaining bilinear current term has smooth kernel \(C(z,y)\) for \(z=(X,k)\); adding \(\int n'(y)B_{d'}({\cal B}^{-1}C(\cdot,y))\dd y\) cancels it. Every remaining product has at least two centered densities and at most one open current (L2.2)--(L2.6).

The error at an ordering switch is decisive. Both incident labels must start in the same enlarged unit strip \(D^+\) of width \(O(1+s)\) for total Fourier range \(s\). The squared normalized column on switching faces costs
\begin{equation}
 \frac{C}{\ell^3}\sum_{D\ {\rm unit}}\langle N_{D^+}^2\rangle
 =O((1+s)^2/\ell^2)\label{eq:switch}
\end{equation}
by Eq.~\eqref{eq:localbound}. Pairing with the contact bra now costs \(O(\ell^{-1})\) after range integration. Using the square of the entire window count would leave a term of order \(\ell^{-1/2}\).

\paragraph{Cells and correlations.}
Translate a grid of length \(L=B\sqrt\ell\) uniformly and write \(h=L/\ell\). On the sharp Neumann marginal of a buffered Euler window split at count \(M\ell\), after differentiating. On the low-count part retain the actual joint state of tapered periodic cells. Let \(\mathcal A\) sum their grid-averaged marginal relative entropies to the frozen spectral states and the energy, count and volume cost on the high-count part, each weighted by the corresponding probability. The signed midpoint displacement averages to zero before the seams are charged. With \(c_0>0\), and \(P_{\rm mic}\) the corrected reading just constructed, L3--L4 give
\begin{align}
 c_0\mathcal A&\le E+C(\ell/L+\ell h^2+1),\notag\\
 \ell|P_{\rm mic}|&\le\eta\mathcal A+C_\eta\ell/L+o_B(L),\notag\\
 |(E+\ell P_{\rm mic})'|&\le C_\eta(\mathcal A+\ell/L)+o_B(L).\label{eq:gron}
\end{align}
Choose \(d\) then \(d'\) for \(\eta<c_0/4\). The two centered densities permit an entropy bound on their squared deviations with the open current left on a separate cell. Repeated cell indices require subdivision at a fixed resolution, sent to infinity after the volume limit. The bound retains correlations between cells. The instantaneous minimum of \(E\) is \(O(\ell/L+\ell h^2+1)\), attained initially. Gronwall's inequality gives a limsup in Eq.~\eqref{eq:rate}, after division by \(\sqrt\ell\), bounded by \(C_{T_0}/B\). Send \(B\to\infty\) last.

At a prescribed center keep one fixed tapered copy of length \(\delta\sqrt\ell\) while translating the outer grid. The new seams cost \(o(\sqrt\ell)\) in count because the limiting positive energy measure has no atoms. The limsup of this marginal's entropy cost per length is at most \(C/(\delta B)\). Its translation average therefore tends locally to the unique maximizer. Meanwhile spatial translation \(U_z\) commutes with the evolution. The symmetric second difference of the exact initial logarithm bounds the sum of the two relative entropies to translations by \(\pm z\) by \(Cz^2/\ell\) for \(|z|\le\ell\). Pinsker's inequality replaces the short average by the central state at trace cost \(C\delta\). Taking the volume limits, then \(B\to\infty\), then \(\delta\downarrow0\) proves Eq.~\eqref{eq:center}.

\paragraph{Energy flux without a cutoff.}
The third power of rapidity requires a separate estimate. Write \(\gamma=\Gamma_{\ell\tau}\), \(\Xi=\sqrt\gamma\) and \(\mathcal L Z=(-\log\Sigma_\tau)Z-Z(-\log\gamma)\) on Hilbert--Schmidt operators. The squared overlaps of \(\Xi\) between the two eigenbases give a probability law of left minus right logarithmic energies \(d\). Its mean is \(D=D(\gamma\Vert\Sigma_\tau)\), and \(\mathbb E\ee^{-d}=1\). The exact Gibbs logarithms give
\begin{equation}
 \mathbb E d^2=\|\mathcal L\Xi\|_2^2\le C\ell(D+1)=o(\ell^{3/2}).\label{eq:logs}
\end{equation}
For \(|d|\le2\ell\) use \(\mathbb E|d|\le D+2\). Above this scale a smooth spectral filter has weight at most \((D+2)/\ell\); its right marginal is dominated by \(C\gamma\). In the high part of the quadratic pairing move the initial tilt to the right of \(\Xi\). Its commutator has squared norm \(O(\ell)\) by the Gibbs double-commutator bound. Moving \(\mathcal L\) once then leaves two currents with a slow derivative and a term bounded by \(C\sqrt{\ell(D+1)}\|\mathcal L\Xi\|_2\) (L7). This is the step using the actual initial logarithm as well as its relative entropy.

Cut the wave through empty strips selected by the particle configuration. A smooth partition of unity in squared weights preserves the cusp and places the pieces in periodic operator domains (L6). Transferring the first two logarithmic moments to cells of length comparable to \(\sqrt\ell\) costs a surface term \(O(\sqrt\ell)\) in the mean. The summed squared error of the marks is at most \(C\ell(1+\log\ell)^C\). The Hamiltonian error contains a small multiple of the sum of the cell energy squares, which can be absorbed (L8). Split each cell separately at energy \(2C_1\) times its length, for a sufficiently large constant \(C_1\). Denote the summed unnormalized energies and fourth spectral moments on the typical and exceptional parts by \(e_\pm,q_\pm\), respectively. Then
\begin{equation}
 e_+,q_+=O(\ell),\qquad e_-=O(\sqrt\ell),\quad q_-=o(\ell^{3/2}).\label{eq:tails}
\end{equation}
The typical fourth moment uses a truncated exponential estimate obtained by deleting selected Bethe integers (L9.2).

For the cell-integrated current the cubic spectral charge is diagonal across the split, but a tangential contact term remains. The exceptional diagonal of the current costs \(C\sqrt{e_-q_-}\); the cross term costs \(C(e_+q_+e_-q_-)^{1/4}\) by a half derivative on each side of the face (Appendix~\ref{app:current}). Both are \(o(\ell)\). On typical parts, Eq.~\eqref{eq:mean} and the energy bound give strong convergence of first derivatives and pair traces of local purifications. The fourth moment bounds the second chamber derivatives and tangential derivatives weakly. This suffices for all products in the physical flux. The projection can refill the empty strips; L10 bounds the projected end energy by exhausting the integrated energy away from the ends. The homogeneous boundary variation with mark values \(k_i^2\) then gives Eq.~\eqref{eq:energy} including the spatial constant.

\section{What the entropy cost can miss}\label{sec:examples}

The location and rapidity of a small component both matter. First, Eq.~\eqref{eq:small} is sufficient but not necessary for the readings in Theorem~\ref{thm:fixed}. Mix \(\Gamma^u\) with the vacuum at weight \(p=\ell/R\). The local spatial-mean error added in Eq.~\eqref{eq:mean} is \(O(p)\) by Eq.~\eqref{eq:localbound}. All the linear readings have the same limits. Yet the entropy of mixing bounds the cost to \(\Gamma^u\) between \(p\log Z^u-s_2(p)\) and \(p\log Z^u\). Dividing by \(\ell\) gives \(P(w_\nu)>0\).

Conversely, even bounded total relative entropy to the state of Theorem~\ref{thm:local} allows a finite change in the physical energy flux. On a joint sequence take \(b\in(2\pi/R)\mathbb N\) nearest to \(R\). Let \(\sigma_R^{\pm b}\) be the thermal state boosted by \(\pm b\) and prepare
\begin{equation}
 \gamma_\pm=(1-b^{-3})\Gamma^u+b^{-3}\sigma_R^{\pm b}.\label{eq:boost}
\end{equation}
Both boosted branches are stationary and translation invariant. Their costs to \(\Gamma^u\) are \(O(R(1+b^2))\) by the Gibbs logarithms and \(\|V[u]\|_{N}\le CN\) in each sector. Convexity gives \(D(\gamma_\pm\Vert\Gamma^u)=O(R/b)=O(1)\). The boosted contribution to local energy is only \(O(1/b)\).

Let \(n_R,e_R,\Pi_R\) denote the thermal number density, energy density and stress. Each chamber derivative shifts by \(ib\) under the positive boost. Substitution in Eqs.~\eqref{eq:current} and \eqref{eq:gauge} gives the homogeneous current \(2b(e_R+\Pi_R)+2b^3 n_R\); unboosted odd readings vanish by parity. The difference of the two mixtures is stationary since the common part cancels. Taking the limit of the finite-ring expectations gives
\begin{equation}
 \lim \ell^{-1}\Tr[(\gamma_+-\gamma_-)\J_h[f_\ell]]
 =4n_\nu\int f(X)\dd X ,\label{eq:boostlimit}
\end{equation}
where \(n_\nu=\rho_\nu(1)>0\). Both sequences have the same local limit in Eq.~\eqref{eq:mean}. Taking that limit before reading the cubic moment loses the rare component.

\paragraph{Resolving the scattering displacement.}
Two spectral calculations in Supplement N compare dressed propagation with streaming at \(2k\), using finite-ring energy differences~\cite{DDKY,Wat,CC}. In a collision of oppositely modulated peaks at \(c=2\), \(\ell=16\), \(\tau=0.55\), the second activity coefficient of the imaginary first current harmonic is \(+0.08974\). GHD gives \(+0.09010\); bare streaming gives \(-0.00419\) from the limiting roots and \(-0.00382\) with a finite-ring midpoint prescription. At \(\tau=1.10\) the contact harmonic still has the opposite sign from its Euler value at all three sampled lengths. A ground-state phase kick at fixed density gives an independent linear-response comparison (N3). These finite-wavelength probes concern regular pulses; Eq.~\eqref{eq:gap} instead results from increasing the resolution of the preparation.

The distinction is between transporting a rapidity measure and evaluating a nonlinear or unbounded observable of the gas. Refocusing keeps the measure but changes the instantaneous stress. A rare boost keeps even the energy-weighted interval limit but changes a cubic current. For a general fixed smooth drive or scalar release, prescribed-center trace convergence at positive time and the uncut energy flux remain open. Even in class (ii), upgrading Eq.~\eqref{eq:center} to a weighted norm requires uniform integrability of the local energy at the chosen center.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25820454/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25820454}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{Torch}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations and to the numerical experiments.
\end{acknowledgments}
\section*{Data availability}
The analytic figure, the finite-ring tables and the programs used for the comparisons in Supplement N are included in the source archive.
\appendix
\setcounter{secnumdepth}{1}
\section{The physical current and its absolute normalization}\label{app:current}

In a normalized symmetric wave \(\Psi\), use configuration measure \(dx\), \(g_i=g(x_i)\), \(\delta_{ij}=\delta(x_i-x_j)\) and an inner product linear in its second slot. Write
\begin{align}
 n[g]&=\sum_i\langle\Psi,g_i\Psi\rangle,\qquad p[g]=\sum_i\Im\langle\Psi,g_i\partial_i\Psi\rangle,\notag\\
 \Cont[g]&=2\sum_{i<j}\int g_i\delta_{ij}|\Psi|^2\dd x,\notag\\
 h[g]&=\sum_i\int g_i|\partial_i\Psi|^2\dd x+c\Cont[g].\label{eq:forms}
\end{align}
A face integral uses one common integration variable. For the line transform of WS Lemma 1 write \(U\) for the labelled transform with the phase in T1, \(B_i=U^*b_R(k_i)U\). The mapping \(F\mapsto(U^*F,c^{-1/2}([U^*F]_{ij})_{i<j})\) is contractive, with jumps taken from \(x_i<x_j\) to \(x_i>x_j\). Inversion factors have one-sided support~\cite{TW}; their displacement bound gives the short-arc prescription of WS (2.1)--(2.4). In particular each retained mode defines a local form even though a single labelled mark need not be symmetric.

The current on finite Bethe sums is
\begin{equation}
 \begin{aligned}
 \J_{b_R}[g]=\Re\, i\Big\{&2\sum_i\langle\partial_i\Psi,g_i B_i\Psi\rangle
 +\sum_i\langle\Psi,g'_i B_i\Psi\rangle\\
 &+\sum_{i<j}\int\delta_{ij}\bar\Psi g_i[B_i\Psi-B_j\Psi]_{ij}\dd x\Big\} .
 \end{aligned}\label{eq:current}
\end{equation}
At contact the two spatial coefficients agree, so the sum in Eq.~\eqref{eq:mark} is continuous. The cusp cancels the interaction in its commutator; integrating the remaining chamber derivative by parts gives the displayed jump (T6.1--T6.3). On a fixed buffer \(J\) the absolute mean current is bounded by a constant times
\begin{equation}
 \|\mu_b\|_{\rm TV}\big(\|g\|_\infty\sqrt{\langle H_J\rangle\langle N_J\rangle}
 +\|g'\|_\infty\langle N_J\rangle\big).
\end{equation}
Use each mode's own buffer before integrating the Fourier tail. This bound transfers Eq.~\eqref{eq:mean} to the current. On chamber waves the polynomial marks \(k,k^2\) act by \(-i\partial_i,-\partial_i^2\). One obtains
\begin{align}
 \J_1&=2p,\quad \J_k[g]=\Pi[g]=2h[g]-c\Cont[g]-n[g'']/2,\notag\\
 q_{k^2}[g]&=h[g]-n[g'']/2,\quad \J_h[g]=\J_{k^2}[g]+p[g''] .\label{eq:gauge}
\end{align}
The uncut form extends to the graph domain of \(H\) at fixed number (T6.11). Where it exists, \(i[H,h[g]]=\J_h[g']\) identifies its limit for zero-integral spatial tests in time distributions from the energy limit.

For absolute calibration vary the right side of the logarithmic Bethe equations \(R k_i+\sum_j2\arctan((k_i-k_j)/c)=2\pi I_i\) by \(\eta b_R(k_i)\), with the added values fixed at the original roots. Write \(G^{\rm B}\) for the Jacobian. The derivative \(F\) of the wave has a seam mismatch \(iB_i\Psi\) and the corresponding derivative mismatch. Subtracting \(i\sum_i x_iB_i\Psi/R\) makes it periodic. Pair its equation with \(\Psi\); the remaining bulk and face terms give Eq.~\eqref{eq:current} with \(g=1\). Thus
\begin{equation}
 \frac{\J_{b_R}[1]}R=E'(0)=2k^{\mathsf T}(G^{\rm B})^{-1}b_R
 =\frac1R\sum_i b_R(k_i)v_i,\label{eq:gaudin}
\end{equation}
where \(G^{\rm B}v=2Rk\). This derives the inverse-Gaudin expression~\cite{BPP} for the continuum current. The discrete equation is Eq.~\eqref{eq:ghd} on the empirical roots. Concentration and the energy tail bound pass Eq.~\eqref{eq:gaudin} to the homogeneous mixture (T6.5--T6.7). For the uncut form use the fixed values \(k_i^2\) on each vector and the fourth-moment estimate of L9--L10.

On a periodic cell put \(Q_j=\sum_i k_i^j\) spectrally and \(P_{ij}=-i(\partial_i+\partial_j)\) on a pair face. In the graph domain,
\begin{align}
 \langle Q_4\rangle&=\sum_i\|\partial_i^2\Psi\|_{\rm ch}^2+2c\sum_{i<j}\|P_{ij}\Psi\|_{ij}^2\notag\\
 &\hspace{9mm}+6c^2\sum_{i<j<k}\|\Psi\|_{ijk}^2,\notag\\
 \J_h[1]&=2\langle Q_3\rangle-2c\sum_{i<j}\langle\Psi,P_{ij}\Psi\rangle_{ij}.\label{eq:faces}
\end{align}
Integrating twice in chambers gives the pair derivative; along that face its jump across a third label gives \(2c^2\) per pair choice (L6.1; cf.~Ref.~\cite{DK}). For energy \(e\) and fourth moment \(q\) of a component, spectral interpolation gives \(\sum_{i<j}\||P_{ij}|^{1/2}\Psi\|_{ij}^2\le C\sqrt{eq}\). Polarizing the last term in Eq.~\eqref{eq:faces} yields precisely the cross-term bound used with Eq.~\eqref{eq:tails}.

\section{Continuity of the interval state}\label{app:interval}

Weak filling convergence does not by itself imply entropy convergence. The refocusing argument uses a separate static reconstruction. On a ring with distinct roots \(Y\) write \(\lambda_Y=R^{-1}\sum_{y\in Y}\delta_y\) and \(\mu_Y=\lambda_Y/(1+K*\lambda_Y)\). In the ordered simplex on an interval of length \(d\), its reduced block of exactly \(m\) particles equals
\begin{equation}
 \frac{\displaystyle\sum_{n\ge m}\frac1{n!}\int C_m(d;\boldsymbol k)\dd\mu_Y^{\otimes n}}
 {\displaystyle\sum_{n\ge0}\frac{(-1)^n}{n!}\int\det[K(k_i-k_j)]\dd\mu_Y^{\otimes n}} .\label{eq:subset}
\end{equation}
The numerator keeps both coordinate lists; its coefficient vanishes at repeated labels. Splitting the Bethe wave at the endpoints and extracting the shared-root residues of the exterior scalar product gives Eq.~\eqref{eq:subset} (I.5--I.15). The key control is uniform summability in \(n\). A spin-one representation bounds the normalized overlap by a product whose logarithm contains the negative term
\begin{equation}
 -\frac1{16}\int_0^1 t\left|\sum_{u\in U}\ee^{itu/c}\right|^2\dd t
\end{equation}
for each exterior list \(U\). It gives quadratic suppression in the list size when most roots lie on a fixed compact; tightness controls the complement (I.16--I.20). The denominator is bounded away from zero by its cycle expansion for a common filling gap. The mean number controls the tail in \(m\).

Replacing \(\mu_Y\) by \(\theta\dd k/(2\pi)\) therefore gives trace-norm continuity for weak convergence of these measures under the common gap and Gaussian envelope. The mean Neumann energy is exactly \(d\rho(k^2)\): lower semicontinuity gives the upper bound and tapering onto a periodic copy gives the lower bound by testing finite-range marks \(0\le b\le k^2\) tending to \(k^2\). Spectral compression then gives the weighted assertion (I6). Differentiating the occupation probabilities for \(m=1,\ldots,4\) through order five bounds the omitted first moment by \(O(d^5)\) at small \(d\), and yields \(\omega_\rho(N_J^3)\le C(1+|J|)^3\) (I7).

At preparation the exact Gibbs optimum controls the frozen free-energy error on a centered interval of length \(L\) by \(C(1+L^2/\ell)\) (T8.2). Take the volume limit at fixed \(L\), then exhaust the line. The ordinary local trace limit is the unique maximizer, and any nonnegative kinetic and interaction energy defects \(\mu_t,\mu_c\) have finite total mass by the two-sided surface bound. Vary coordinates by \(x\mapsto x+h b(x)\) for a smooth compact test \(b\). Differentiate the limiting variational inequality at zero, using the third number moment and a second absolute Fourier-range moment of the fixed drive. The homogeneous marked variation is translation invariant, so for a constant \(\alpha\) one obtains
\begin{equation}
 \beta\int b'\dd(2\mu_t+\mu_c)=\alpha\int b\dd x .
\end{equation}
Translating \(b\) to infinity gives \(\alpha=0\); finite mass and positivity remove both defects. This gives the initial weighted estimate for each fixed smooth drive used in F5, before choosing \(j\).

\section{Support of the inverse drive}\label{app:inverse}

At a fixed \(X\) put \(g=-\log(1-\theta_0)+\log(1-\theta_\nu)\). For class (ii) the logit difference and \(g\) are compactly supported. Beyond that support \(u=\K g\), analytic in \(|\Im k|<c\) and decaying at infinity. If \(u\) also has compact rapidity support, then \(\K g\) vanishes identically by analyticity. Its multiplier \(\ee^{-c|s|}\) is strictly positive, so \(g=0\). More generally, for the first nonzero moment \(m_j=\int p^jg(p)\dd p\), the leading tail is \(c(j+1)m_j/(\pi k^{j+2})\). Such a moment exists for nonzero compact \(g\) by polynomial density. Thus every nontrivial drive in (ii) has an algebraic tail, distinct from a Schwartz perturbation or a nonzero scalar potential.

\section{Taking the ring limit first}\label{app:ring}

At fixed \(\ell,t\) first restrict Fourier range and clip the tilt in operator value. The Duhamel expansion then involves products \(\Tr\prod_i A_i\sigma_R^{a_i}\) with bounded local, number-preserving insertions, positive real parts of the gaps and \(\sum_i a_i=1\). For rational real gaps with even denominator \(m\), an exceptional bridge event on one link has inserted weight bounded by its uninserted probability to the power \(1/m\) times \(\prod_i\|A_i\|\), by Schatten Hölder and positivity (T7.2). This permits empty cuts on both sides of the insertions; WS Secs.~8.1--8.2 give the thermal exterior partition ratios. Holomorphy extends convergence to complex gaps and hence to real observation times.

For two Gibbs states with perturbations \(V,W\), the sum of their relative entropies to each other is \(\Tr[(\gamma_W-\gamma_V)(V-W)]\) (T7.3). Removing the value and range cutoffs therefore gives the fixed-scale local trace limit. The variational inequalities give the partition ratios as well. A dyadic decomposition in the two Gibbs logarithms [WS Sec.~8.4; T7] transfers uniform integrability of the thermal energy to the evolved preparation. For Eq.~\eqref{eq:energy}, two configuration-dependent cuts outside the test support also bound the middle energy square uniformly in \(R\) (L7.1). Equation~\eqref{eq:faces} then permits the same strong--weak pairing as in L10. Approximating each inner limit by a sufficiently large ring along any converging sequence of Euler times transfers the joint result to the iterated one.

\bibliography{assets/References}
\end{document}